\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\RND}{RND}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Id}{Id}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}

\title[Basic Spaces of Bounded Rank]{An Explicit Family of Non-Classical Basic Spaces\\ of Matrices of Every Bounded Rank at Least Four}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
A linear space of matrices has bounded rank $r$ if $r$ is the largest rank of its elements and is smaller than both matrix dimensions. Eisenbud and Harris singled out the basic spaces, those that are strongly indecomposable, unexpandable and unliftable, as the building blocks from which all spaces of bounded rank are obtained. Huang and Landsberg classified the basic spaces of bounded rank four, found the first non-classical ones there, and wrote down a family $E_p$ of $2p$-dimensional spaces of $(p+3) \times 2p$ matrices of bounded rank $p+1$ generalizing one of their rank-four examples. We prove that $E_p$ is basic for every $p \ge 3$ and is not isomorphic to any classical space. This gives, for every $r \ge 4$, an explicit non-classical basic space of bounded rank $r$, including all odd $r$. We also give a second family $G_{u,v,w}$, equivariant under $GL_u \times GL_v \times GL_w$, of non-classical basic spaces of bounded rank $v(w-1)+u$ for all $u \ge 1$, $v \ge 2$, $w \ge 3$, and deduce that the generalization of Case~(III) by Huang and Landsberg through matrix multiplication tensors is not basic once its parameter is at least two. The proofs are by hand, and ancillary Macaulay2 scripts confirm the intermediate results in small cases.
\end{abstract}

\maketitle

\section{Introduction}

Let $E \subseteq \C^b \otimes \C^c$ be a linear space of $b \times c$ complex matrices. It has \emph{bounded rank $r$} if $r$ is the maximal rank of an element of $E$ and $r < \min(b, c)$. The study of such spaces goes back to Flanders~\cite{Fla62}, who bounded their dimension. Atkinson and Lloyd~\cite{AL80} introduced primitive spaces, to which the general problem reduces, bounded their sizes, and classified the primitive spaces of bounded rank two; Atkinson~\cite{Atk83} classified those of bounded rank three. Eisenbud and Harris~\cite{EH88} recast the problem in terms of sheaves on the projective space of $E$ and refined the classification problem to the study of \emph{basic} spaces (Definition~\ref{def:basic}). They observed that basic spaces of large bounded rank exist in families with moduli, arising from the linear parts of minimal free resolutions of general projective curves.

The \emph{classical} spaces of bounded rank are the compression spaces, the spaces $\Lambda^2 \C^{2q+1}$ of skew-symmetric matrices, and the spaces $\C^a \subseteq \Hom(\C^a, \Lambda^2 \C^a)$ given by $e \mapsto (v \mapsto e \wedge v)$~\cite[Examples~1.1--1.3]{HL23}. For bounded rank at most three every primitive space is classical or a projection of a classical space: for bounded rank three these are the space $\C^4 \subseteq \Hom(\C^4, \Lambda^2 \C^4)$ and its projections~\cite{Atk83}, \cite[Section~1]{HL23}. Huang and Landsberg~\cite{HL23} classified the basic spaces of bounded rank four: there are exactly four up to isomorphism, two of them classical and two new. They also recorded several constructions generalizing their new examples~\cite[Section~7]{HL23}, among them a family of spaces of bounded rank $b - 2$ in $\C^b \otimes \C^{2b-6}$ generalizing their Case~(III).

We write this family as follows. For $p \ge 2$ put $r = p + 1$, take coordinates $a_1, \dots, a_{2p}$, and let $E_p$ be the space of $(p+3) \times 2p$ matrices
\begin{equation}\label{eq:Ep}
X(a) = \begin{pmatrix} a_1 \Id_r & W(a) \\ U(a) & 0 \end{pmatrix},
\end{equation}
where $W(a)$ is the $r \times (p-1)$ matrix whose first two rows are
\[
(-a_3,\ -a_5,\ \dots,\ -a_{2p-1}) \quad\text{and}\quad (-a_4,\ -a_6,\ \dots,\ -a_{2p})
\]
and whose last $p-1$ rows form $a_2 \Id_{p-1}$, and $U(a)$ is the $2 \times r$ matrix with rows
\[
(-a_2,\ 0,\ -a_3,\ -a_5,\ \dots,\ -a_{2p-1}) \quad\text{and}\quad (0,\ -a_2,\ -a_4,\ -a_6,\ \dots,\ -a_{2p}).
\]
This is exactly the space displayed in~\cite[Section~7, (14)]{HL23}, and $E_3$ is their Case~(III)~\cite[Theorem~2.1]{HL23} after changing the sign of its last two rows.

\begin{theorem}\label{thm:main}
For every $p \ge 3$ the space $E_p$ is a basic space of bounded rank $p+1$, of dimension $2p$, in $\C^{p+3} \otimes \C^{2p}$, and it is not isomorphic to a classical space of bounded rank.
\end{theorem}

\begin{corollary}\label{cor:every-r}
For every $r \ge 4$ there is an explicit non-classical basic space of bounded rank $r$.
\end{corollary}

Eisenbud and Harris showed that non-classical basic spaces exist, without explicit equations, once the bounded rank is large~\cite{EH88}, and Westwick's spaces of constant rank~\cite{Wes96} were the earliest known non-classical spaces of bounded rank~\cite[Section~1]{HL23}. For even $r = 2q$, the generalization of Case~(IV) in~\cite[Section~7]{HL23} gives further candidates. For odd $r \ge 3$ the classical spaces of bounded rank $r$ that are primitive are $\C^{r+1} \subseteq \Hom(\C^{r+1}, \Lambda^2 \C^{r+1})$ and its projections, since $\Lambda^2 \C^{2q+1}$ has even bounded rank and compression spaces of bounded rank $r \ge 2$ are not primitive. Theorem~\ref{thm:main} answers, for this family, the question implicit in~\cite[Section~7]{HL23} of whether the generalizations of Case~(III) remain basic. Section~\ref{sec:family} adds a second, equivariant family (Theorem~\ref{thm:family}), which also settles the generalization of Case~(III) in~\cite[Section~3.5]{HL23} (Corollary~\ref{cor:HL35}). The classification of basic spaces of bounded rank at least five, and the question of Huang and Landsberg about the smallest bounded rank at which basic spaces have moduli~\cite[Question~2.2]{HL23}, remain open.

Spaces of matrices of \emph{constant} rank are a special case of bounded rank and have been studied extensively, from Westwick's examples~\cite{Wes96} to recent constructions and classifications~\cite{LM22,MMR24,MMR25}. The spaces $E_p$ are not of constant rank: the element with $a_3 = 1$ and all other coordinates zero has rank two.

The proof of Theorem~\ref{thm:main} treats the three conditions of Definition~\ref{def:basic} in turn: unliftability (Section~\ref{sec:unlift}) through the rank-neutral directions of Draisma~\cite{Dra06}, unexpandability (Section~\ref{sec:unexp}) through the kernels of $X(a)$, and strong indecomposability (Section~\ref{sec:indec}) through degree-zero endomorphisms of reflexive modules. For $p = 3$ Huang and Landsberg proved basicness with the Buchsbaum--Eisenbud criterion~\cite{BE73} and a computer calculation~\cite[Section~6.8]{HL23}; for $4 \le p \le 6$ the complex they used is not exact (Remark~\ref{rem:not-exact}), and our arguments are independent of it. The proofs do not rely on computer calculations; for $3 \le p \le 6$ an ancillary Macaulay2~\cite{M2} script confirms the intermediate results in exact arithmetic over $\mathbb{Q}$.

\section{Preliminaries}

Let $A = \C^{2p}$ with coordinates $a_1, \dots, a_{2p}$ on $A$, so that $E_p$ is the image of $A$ under $a \mapsto X(a)$, and let $R = \C[a_1, \dots, a_{2p}]$. We use the conventions of~\cite[Section~4.2]{HL23}. A space $E \subseteq B \otimes C$ of $b \times c$ matrices parametrized by $A$ gives a map of sheaves $\varphi \colon B^* \otimes \cO_{\PP A^*} \to C \otimes \cO_{\PP A^*}(1)$; let $\cE$ be its image sheaf and $\cF$ the image sheaf of the transposed map. The space is \emph{primitive} if neither $\cE$ nor $\cF$ has a trivial summand~\cite[Proposition~4.2]{HL23}, which is equivalent to the definition of Atkinson and Lloyd~\cite{AL80}.

\begin{definition}[{Eisenbud--Harris~\cite{EH88}; see~\cite[Section~4.2]{HL23}}]\label{def:basic}
A space $E$ of bounded rank $r$ is \emph{basic} if it is
\begin{enumerate}[label=(\arabic*)]
  \item \emph{strongly indecomposable}: $\cE$ and $\cF$ are indecomposable;
  \item \emph{unexpandable}: $E$ is not a projection of a space of bounded rank $r$ in a larger space of matrices, in the sense of Lemma~\ref{lem:expansion} below (in~\cite{EH88} this is phrased as: $\varphi$ and $\varphi^*(1)$ are the linear parts of kernels of maps of graded free $R$-modules);
  \item \emph{unliftable}: $E$ is not a proper subspace of a space of bounded rank $r$ in $\Hom(B^*, C)$.
\end{enumerate}
\end{definition}

Twisting a sheaf does not change its endomorphisms, so condition~(1) may be checked on the image sheaves of $X$ and of its transpose, viewed as maps of graded free modules.

For a space $E$ of bounded rank $r$, the space of \emph{rank-neutral directions} is
\[
\RND(E) = \{Y \in \Hom(B^*, C) : Y(\ker X) \subseteq \im X \text{ for all } X \in E \text{ with } \rank X = r\}.
\]
It contains $E$. If $E \subsetneq E'$ with $E'$ of bounded rank $r$, then for $X \in E$ of rank $r$ and $Y \in E'$ every element $X + tY$ has rank at most $r$, so $Y$ lies in the tangent space at $X$ of the variety of matrices of rank at most $r$, which is $\{Y : Y(\ker X) \subseteq \im X\}$. Hence $E' \subseteq \RND(E)$, and $\RND(E) = E$ implies that $E$ is unliftable~\cite{Dra06}, \cite[Proposition~4.3]{HL23}.

The space $E_p$ is in the normal form of Atkinson~\cite{Atk83}, \cite[Section~5.1]{HL23}. Its bounded rank can be seen directly. The $j$-th column of $U(a) W(a)$ is
\[
\bigl(a_2 a_{2j+1} - a_2 a_{2j+1},\ a_2 a_{2j+2} - a_2 a_{2j+2}\bigr)^{\mathsf T} = 0.
\]
so $U W = 0$, and with $K$ as in Lemma~\ref{lem:kernels} below, $X K = 0$. At every point with $a_1 \neq 0$ the matrix $K(a)$ has rank $p - 1$, so $\rank X(a) \le 2p - (p-1) = r$, and the top left block shows $\rank X(a) = r$. By density, $E_p$ has bounded rank $r$, and $r < \min(p+3, 2p)$ when $p \ge 2$.

\begin{lemma}\label{lem:kernels}
Let $p \ge 2$, $L = (U \mid -a_1 \Id_2)$ and $K = \binom{W}{-a_1 \Id_{p-1}}$, matrices of linear forms of sizes $2 \times (p+3)$ and $2p \times (p-1)$. Then $L X = 0$ and $X K = 0$. At every point with $a_1 \neq 0$, the rows of $L(a)$ span the left kernel of $X(a)$ and the columns of $K(a)$ span its right kernel. Moreover, $E_p$ is concise: its $2p$ coordinate matrices are linearly independent, and no nonzero constant vector is annihilated by $X(a)$ for all $a$, on either side.
\end{lemma}

\begin{proof}
$L X = (a_1 U - a_1 U,\ U W) = 0$ and $X K = \binom{a_1 W - a_1 W}{U W} = 0$. For $a_1 \neq 0$, $\rank X(a) = r$, so the left kernel has dimension $2$ and the right kernel dimension $p - 1$; $L(a)$ and $K(a)$ have these ranks because of the blocks $-a_1 \Id$. Each coordinate $a_v$ occurs in $X$, with disjoint supports for $a_1$ and $a_2$ and distinct positions for $a_3, \dots, a_{2p}$, so the coordinate matrices are independent. A constant vector $u$ with $u X(a) = 0$ for all $a$ satisfies $u_i a_1 = 0$ for $i \le r$, hence $u_i = 0$ there, and then $u U(a) = 0$ forces $u = 0$; the same holds on the right.
\end{proof}

\section{Unliftability}\label{sec:unlift}

\begin{proposition}\label{prop:unlift}
For $p \ge 2$, $\RND(E_p) = E_p$. In particular $E_p$ is unliftable.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:kernels}, a matrix $Y$ lies in $\RND(E_p)$ only if $L(a) Y K(a) = 0$ for all $a$ with $a_1 \neq 0$, hence identically in $R$. Write $Y$ in blocks of sizes $(r, 2) \times (r, p-1)$, as $Y = \bigl(\begin{smallmatrix} Y_{11} & Y_{12} \\ Y_{21} & Y_{22} \end{smallmatrix}\bigr)$. Then
\[
L Y K = U Y_{11} W - a_1 (Y_{21} W + U Y_{12}) + a_1^2 Y_{22}.
\]
Since $U$ and $W$ do not involve $a_1$, this vanishes identically if and only if
\[
Y_{22} = 0, \qquad Y_{21} W(a) + U(a) Y_{12} = 0, \qquad U(a) Y_{11} W(a) = 0.
\]

\emph{The middle equation.} Write the rows of $Y_{21}$ as $\alpha$ and $\beta$, and let $y_{i,j}$ be the entries of $Y_{12}$, with $1 \le j \le p-1$. The $(1, j)$ entry of $Y_{21} W + U Y_{12}$ is
\[
-\alpha_1 a_{2j+1} - \alpha_2 a_{2j+2} + \alpha_{j+2} a_2 - a_2 y_{1,j} - \sum_{k=1}^{p-1} a_{2k+1} y_{k+2,j},
\]
and the $(2, j)$ entry is
\[
-\beta_1 a_{2j+1} - \beta_2 a_{2j+2} + \beta_{j+2} a_2 - a_2 y_{2,j} - \sum_{k=1}^{p-1} a_{2k+2} y_{k+2,j}.
\]
Comparing coefficients of $a_2$, $a_{2k+1}$ and $a_{2k+2}$ gives $y_{1,j} = \alpha_{j+2}$, $y_{2,j} = \beta_{j+2}$, $\alpha_2 = \beta_1 = 0$, and $y_{k+2,j} = -\delta_{kj} \alpha_1 = -\delta_{kj} \beta_2$. With $m = -\alpha_1 = -\beta_2$ and $\mu = (m, -\alpha_3, -\beta_3, -\alpha_4, -\beta_4, \dots)$ in the coordinates $a_2, a_3, a_4, \dots, a_{2p}$, this says exactly $Y_{21} = U(\mu)$ and $Y_{12} = W(\mu)$.

\emph{The last equation.} Put $Z = Y_{11}$. The $(1, j)$ entry of $U Z W$ is
\[
-a_2\bigl(-Z_{11} a_{2j+1} - Z_{12} a_{2j+2} + Z_{1,j+2} a_2\bigr) - \sum_{k=1}^{p-1} a_{2k+1}\bigl(-Z_{k+2,1} a_{2j+1} - Z_{k+2,2} a_{2j+2} + Z_{k+2,j+2} a_2\bigr).
\]
The coefficient of $a_2^2$ gives $Z_{1,j+2} = 0$; that of $a_2 a_{2j+2}$ gives $Z_{12} = 0$; those of $a_2 a_{2k+1}$ give $Z_{11} = Z_{j+2,j+2}$ for $k = j$ and $Z_{k+2,j+2} = 0$ for $k \neq j$; those of $a_{2k+1} a_{2j+1}$ and $a_{2k+1} a_{2j+2}$ give $Z_{k+2,1} = Z_{k+2,2} = 0$. The $(2, j)$ entry, with $a_{2k+2}$ in place of $a_{2k+1}$ in the sum and $Z_{2,\cdot}$ in place of $Z_{1,\cdot}$, gives in the same way $Z_{2,j+2} = 0$, $Z_{21} = 0$ and $Z_{22} = Z_{j+2,j+2}$. Hence $Z = \lambda \Id_r$ for some $\lambda \in \C$.

Therefore every $Y \in \RND(E_p)$ equals $X(\lambda, \mu)$, so $\RND(E_p) \subseteq E_p$, and the reverse inclusion always holds.
\end{proof}

\section{Unexpandability}\label{sec:unexp}

We view $X$ as a map $R^{2p}(-1) \to R^{p+3}$, $L$ as a map $R^{p+3} \to R^2(1)$ and $K$ as a map $R^{p-1}(-2) \to R^{2p}(-1)$, so that all three have linear entries.

\begin{lemma}\label{lem:expansion}
Let $p \ge 3$, and let $E' \subseteq \C^{b'} \otimes \C^{c'}$ be a space of bounded rank $r$ parametrized by $A' $, with a linear surjection $\pi \colon A' \to A$, such that after a change of bases the top left $(p+3) \times 2p$ block of the matrix $X'(a')$ of $E'$ is $X(\pi(a'))$. Then, after a further change of bases that fixes this block, $X'(a') = \bigl(\begin{smallmatrix} X(\pi(a')) & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$. In particular, no concise space of bounded rank $r$ in a larger space of matrices projects onto $E_p$.
\end{lemma}

\begin{proof}
Let $w(a')$ be the part of an additional column of $X'(a')$ lying in the first $p+3$ rows. The submatrix formed by the first $p+3$ rows of $X'$ has rank at most $r$, and so does $X(\pi(a'))$, which has rank exactly $r$ when $a_1 \neq 0$; hence $w(a') \in \im X(\pi(a')) = \ker L(\pi(a'))$ for such $a'$, and so $L(\pi(a')) w(a') = 0$ identically. Choose a splitting $A' = A \oplus \ker \pi$ and write $w(a, k) = w_1(a) + w_0(k)$ with $w_1, w_0$ linear. Then $L(a) w_0(k) = -L(a) w_1(a)$ for all $a$ and $k$; taking $k = 0$ gives $L(a) w_1(a) = 0$, hence $L(a) w_0(k) = 0$ for all $a$, and each value $w_0(k)$ is a constant vector annihilated by $L(a)$ for all $a$, which is zero by Lemma~\ref{lem:kernels}. So $w = w_1$ is a linear column with $L w = 0$, which by Proposition~\ref{prop:unexp}(b) below is a constant linear combination of the columns of $X$; a column operation makes it zero. The same argument with rows, the right kernel $K$ and Proposition~\ref{prop:unexp}(a) clears the additional rows in the first $2p$ columns. If the remaining corner block $Z(a')$ were nonzero, then at a general point $\rank X'(a') = \rank X(\pi(a')) + \rank Z(a') > r$. Hence $Z = 0$.
\end{proof}

\begin{proposition}\label{prop:unexp}
Let $p \ge 3$.
\begin{enumerate}[label=(\alph*)]
  \item The dual complex $R^{p+3} \xrightarrow{X^{\mathsf T}} R^{2p}(1) \xrightarrow{K^{\mathsf T}} R^{p-1}(2)$ is exact at $R^{2p}(1)$.
  \item $\ker L$ has no element of degree $0$, and its elements of degree $1$ are exactly the linear combinations of the columns of $X$.
\end{enumerate}
Consequently $\varphi$ is the linear part of $\ker L$ and $\varphi^*(1)$ is $\ker K^{\mathsf T}$, and by Lemma~\ref{lem:expansion}, $E_p$ is unexpandable.
\end{proposition}

\begin{proof}
(a) Let $v = (v_{\mathrm{top}}, v_{\mathrm{bot}}) \in R^r \oplus R^{p-1}$ with $K^{\mathsf T} v = W^{\mathsf T} v_{\mathrm{top}} - a_1 v_{\mathrm{bot}} = 0$. If $v_{\mathrm{top}} = a_1 c + U^{\mathsf T} d$ for some $c \in R^r$ and $d \in R^2$, then, since $W^{\mathsf T} U^{\mathsf T} = 0$, we get $a_1 v_{\mathrm{bot}} = a_1 W^{\mathsf T} c$, so $v = X^{\mathsf T}(c, d)$. It therefore suffices to show that every $v_{\mathrm{top}}$ with $W^{\mathsf T} v_{\mathrm{top}} \equiv 0 \pmod{a_1}$ lies in $a_1 R^r + \im U^{\mathsf T}$. Since $U$ and $W$ do not involve $a_1$, we may reduce modulo $a_1$ and work in $\bar R = \C[a_2, \dots, a_{2p}]$. There, $W^{\mathsf T} v = 0$ means
\[
a_2 v_{j+2} = a_{2j+1} v_1 + a_{2j+2} v_2 \qquad (1 \le j \le p-1).
\]
Modulo $a_2$, the equations for $j = 1, 2$ form a linear system in $v_1, v_2$ with determinant $a_3 a_6 - a_4 a_5 \neq 0$ in the domain $\C[a_3, \dots, a_{2p}]$; this uses $p \ge 3$. Hence $v_1 = a_2 w_1$ and $v_2 = a_2 w_2$, and then $v_{j+2} = a_{2j+1} w_1 + a_{2j+2} w_2$ for all $j$, that is, $v = -(w_1 U_1 + w_2 U_2)^{\mathsf T}$, where $U_1, U_2$ are the rows of $U$.

(b) Let $w = (w_{\mathrm{top}}, w_{\mathrm{bot}})$ with $U w_{\mathrm{top}} = a_1 w_{\mathrm{bot}}$. If $w$ is constant, comparing degrees gives $w_{\mathrm{bot}} = 0$ and $U w_{\mathrm{top}} = 0$, so $w_{\mathrm{top}} = 0$, because the columns of $U$ are linearly independent forms or zero and the nonzero ones are distinct coordinates. If $w$ is linear, write $w_{\mathrm{top}} = a_1 c + w'$ with $c$ constant and $w'$ free of $a_1$. Comparing the parts divisible by $a_1$ gives $w_{\mathrm{bot}} = U c$ and $U w' = 0$. Reducing $U w' = 0$ modulo $a_2$ shows that the last $p - 1$ entries $v_1, \dots, v_{p-1}$ of $w'$ form, modulo $a_2$, a linear syzygy of
\[
M' = \begin{pmatrix} a_3 & a_5 & \cdots & a_{2p-1} \\ a_4 & a_6 & \cdots & a_{2p} \end{pmatrix}.
\]
Write $v_j \equiv \sum_k A_{jk} a_{2k+1} + B_{jk} a_{2k+2}$ with constants $A_{jk}, B_{jk}$. The first row of $M' v = 0$ has coefficient $B_{jk}$ at the monomial $a_{2j+1} a_{2k+2}$, so $B = 0$, and its remaining part forces $A$ to be skew-symmetric. The second row then has coefficient $A_{jk}$ at $a_{2j+2} a_{2k+1}$, so $A = 0$. Hence $v_j = \lambda_j a_2$ with constants $\lambda_j$, and $U w' = 0$ then gives $w'_1 = -\sum_j \lambda_j a_{2j+1}$ and $w'_2 = -\sum_j \lambda_j a_{2j+2}$, that is, $w' = \sum_j \lambda_j W_j$, with $W_j$ the columns of $W$. So $w = \sum_i c_i X_{\cdot,i} + \sum_j \lambda_j X_{\cdot,r+j}$.

By (b), the degree-one part of $\ker L$ is spanned by the columns of $X$, which are its minimal generators of degree one; so $\varphi$ is the linear part of $\ker L$. By (a), $\ker K^{\mathsf T}$ is generated by the rows of $X$, so $\varphi^*(1)$ is the kernel of $K^{\mathsf T}$; in particular a row of linear forms $u$ with $u K = 0$ is a constant combination of rows of $X$, which is the statement used in Lemma~\ref{lem:expansion}.
\end{proof}

\begin{remark}\label{rem:not-exact}
For $p = 3$ the complex $R^2 \to R^6 \to R^6 \to R^2$ formed by $K$, $X$ and $L$ is exact, which is the route of~\cite[Section~6.8]{HL23}. For $4 \le p \le 6$ it is not exact at $R^{p+3}$: according to the ancillary script, $\ker L$ has minimal generators of degree two besides the columns of $X$, one for $p = 4$, four for $p = 5$ and ten for $p = 6$. Since unexpandability concerns only linear parts, these generators play no role below; we have not determined their general pattern.
\end{remark}

\section{Strong indecomposability}\label{sec:indec}

\begin{lemma}\label{lem:end}
Let $p \ge 2$. If $\Phi$ is a constant $(p+3) \times (p+3)$ matrix and $T$ a constant $2 \times 2$ matrix with $L(a) \Phi = T L(a)$, then $\Phi = \lambda \Id$ and $T = \lambda \Id$ for some $\lambda \in \C$.
\end{lemma}

\begin{proof}
Write $\Phi$ in blocks of sizes $(r, 2) \times (r, 2)$. Then $L \Phi = (U \Phi_{11} - a_1 \Phi_{21},\ U \Phi_{12} - a_1 \Phi_{22})$ and $T L = (T U, -a_1 T)$. Comparing the parts involving $a_1$ gives $\Phi_{21} = 0$, $\Phi_{22} = T$, $U(a) \Phi_{12} = 0$ and $U(a) \Phi_{11} = T U(a)$. A constant vector $v$ with $U(a) v = 0$ for all $a$ is zero, so $\Phi_{12} = 0$. In $U \Phi_{11} = T U$, the coefficient of $a_2$ gives that the first two rows of $\Phi_{11}$ are $(T \mid 0)$. The coefficient of $a_{2k+1}$, which occurs in $U$ only at the position $(1, k+2)$, gives that row $k+2$ of $\Phi_{11}$ equals $T_{11} e_{k+2}$ and that $T_{21} = 0$. The coefficient of $a_{2k+2}$ gives that row $k+2$ equals $T_{22} e_{k+2}$ and that $T_{12} = 0$. Hence $T_{11} = T_{22} = \lambda$ and $\Phi_{11} = \lambda \Id_r$.
\end{proof}

\begin{proposition}\label{prop:indec}
For $p \ge 3$, the sheaves $\cE$ and $\cF$ have only scalar endomorphisms (they are simple). In particular $E_p$ is strongly indecomposable, and hence primitive.
\end{proposition}

\begin{proof}
\emph{The sheaf $\cF$.} Let $M_F \subseteq R^{2p}$ be the module generated by the rows of $X$. By Proposition~\ref{prop:unexp}(a), $M_F = \ker K^{\mathsf T}$, the kernel of a map of free modules, so $M_F$ is reflexive. Since $R$ is a polynomial ring in $2p \ge 6$ variables, the module of twisted global sections of the reflexive sheaf $\widetilde{M_F}$ is $M_F$, and $\Hom(M_F, M_F)$ is reflexive; hence $H^0(\End \cF) = \End_R(M_F)_0$. The rows of $X$ generate $M_F$ in a single degree, and their relations are generated by the rows of $L$: a relation is a vector $u$ with $u X = 0$, and the left kernel of $X$ is generated by the rows of $L$, because these span it over the fraction field and the $2 \times 2$ minors $a_1^2$ and $a_2^2$ of $L$ are coprime. A degree-zero endomorphism of $M_F$ is therefore given by a constant matrix $\Phi$ with $L \Phi = T L$ for a constant $T$; it is zero only if $\Phi X = 0$, which forces $\Phi = 0$ by Lemma~\ref{lem:kernels}. By Lemma~\ref{lem:end}, $\End_R(M_F)_0 = \C$.

\emph{The sheaf $\cE$.} Let $N \subseteq R^{p+3}$ be the module generated by the columns of $X$. The $r \times r$ minors of $X$ include $a_1^r$ and $\pm a_2^{p+1}$, so they have no common factor, and the inclusion $N \subseteq \ker L$ is an isomorphism away from a closed set of codimension at least $2$. Hence the reflexive hull of $\cE$ is $\widetilde{\ker L}$. Indeed, $\ker L$ is reflexive, being the kernel of a map of free modules, and two torsion-free modules that agree outside codimension two have the same reflexive hull. Since $\cE$ is torsion-free, $\End \cE$ embeds in $\End \cE^{**}$, so it suffices to show that $\widetilde{\ker L}$ is simple. Let $M = \coker(L^{\mathsf T} \colon R^2 \to R^{p+3})$, so that $\ker L = \Hom_R(M, R)$. The kernel of $X^{\mathsf T} \colon R^{p+3} \to R^{2p}$ is the image of $L^{\mathsf T}$, as shown in the first part, so $M \cong M_F$, which is reflexive. Duality is then an anti-equivalence between $M$ and $M^* = \ker L$, so $\End_R(\ker L)$ is anti-isomorphic to $\End_R(M)$. A degree-zero endomorphism of $M$ lifts to a constant matrix $\Phi$ with $\Phi L^{\mathsf T} = L^{\mathsf T} T'$; the image of $L^{\mathsf T}$ has no elements of degree zero, so the lift is unique. By Lemma~\ref{lem:end}, applied to $\Phi^{\mathsf T}$ and $T'^{\mathsf T}$, $\End_R(M)_0 = \C$. As in the case of $\cF$, $H^0(\End \widetilde{\ker L}) = \End_R(\ker L)_0 = \C$.

A simple sheaf is indecomposable, and a sheaf with a trivial summand of positive corank is decomposable, so $E_p$ is strongly indecomposable and primitive.
\end{proof}

\begin{remark}
Since $M \cong M_F$, the second half of the proof is the dual of the first; the argument through $\ker L$ identifies the reflexive hull of $\cE$ directly.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}

By Propositions~\ref{prop:unlift}, \ref{prop:unexp} and~\ref{prop:indec}, $E_p$ is basic of bounded rank $r = p + 1$ for every $p \ge 3$, and by Lemma~\ref{lem:kernels} it is concise of dimension $2p$, so its format $(p+3) \times 2p$ and its dimension are isomorphism invariants. Every classical basic space of bounded rank $r$ has a side of size exactly $r + 1$: this is $\Lambda^2 \C^{r+1}$ when $r$ is even and $\C^{r+1} \subseteq \Hom(\C^{r+1}, \Lambda^2 \C^{r+1})$, of format $(r+1) \times \binom{r+1}{2}$; compression spaces are not primitive. The sides of $E_p$ are $r + 1 + 1 = p + 3$ and $2r - 2 = 2p$, and $2r - 2 \ge r + 2$ because $r \ge 4$. So $E_p$ is not isomorphic to a classical space, or to the transpose of one. This proves Theorem~\ref{thm:main}, and Corollary~\ref{cor:every-r} follows by taking $p = r - 1$. \qed

\section{A three-parameter equivariant family}\label{sec:family}

In this section we give a second family of non-classical basic spaces. It has three integer parameters, and its symmetry group contains a product of three general linear groups. It also explains the generalization of Case~(III) in~\cite[Section~3.5]{HL23}.

Let $P$, $Q$, $S$ be complex vector spaces of dimensions $u$, $v$, $w$. Put $A = (P \otimes Q) \oplus S$, and view $x \in P \otimes Q$ as a linear map $x \colon P^* \to Q$, with transpose $x^{\mathsf T} \colon Q^* \to P$. For $s \in S$ let $\iota_s$ denote contraction with $s$ on $\Lambda^\bullet S^*$, and for $x \in P \otimes Q$ let $x \cdot {}$ denote contraction of the $P^*$-factor against $x$, so that $x \cdot (\mu \otimes \alpha) = x(\mu) \otimes \alpha$ for $\mu \in P^*$, where $x(\mu) \in Q$. Put
\[
C_0 = (P^* \otimes S^*) \oplus (Q \otimes \Lambda^2 S^*), \qquad B_0 = (Q \otimes S^*) \oplus P^*,
\]
and for $a = (x, s) \in A$ define $\Gamma(a) \in \Hom(C_0, B_0)$ by
\[
\Gamma(a)(z, \beta) = \bigl(x \cdot z + (\Id_Q \otimes \iota_s)\beta,\ \iota_s z\bigr).
\]
Let $G_{u,v,w} = \{\Gamma(a) : a \in A\}$, a space of $(vw + u) \times (uw + v\binom{w}{2})$ matrices. The group $GL(P) \times GL(Q) \times GL(S)$ acts on $A$, $B_0$ and $C_0$, and $\Gamma$ is equivariant. Let $R = \operatorname{Sym}(A^*)$.

For $\nu \in Q^*$ define the covector $\ell_\nu(a) = (\nu \otimes s,\ -x^{\mathsf T}(\nu)) \in B_0^* = (Q^* \otimes S) \oplus P$, where $x^{\mathsf T}(\nu) \in P$ is the contraction of $x$ with $\nu$. For $\varepsilon \in P^* \otimes \Lambda^2 S^*$ and $\gamma \in Q \otimes \Lambda^3 S^*$ define
\[
\Psi(a)(\varepsilon, \gamma) = \bigl(\iota_s \varepsilon,\ -x \cdot \varepsilon + (\Id_Q \otimes \iota_s)\gamma\bigr) \in C_0.
\]
Both are linear in $a$.

\begin{theorem}\label{thm:family}
Let $u \ge 1$, $v \ge 2$ and $w \ge 3$. Then $G_{u,v,w}$ is a non-classical basic space of dimension $uv + w$ and of bounded rank $v(w-1) + u$, and every element with $s \neq 0$ has rank exactly $v(w-1) + u$. For example, $G_{u,2,3}$ has bounded rank $u + 4$, so every bounded rank $r \ge 5$ occurs.
\end{theorem}

\begin{lemma}\label{lem:G-kernels}
Let $a = (x, s)$ with $s \neq 0$.
\begin{enumerate}[label=(\alph*)]
  \item The covectors $\ell_\nu(a)$, $\nu \in Q^*$, are linearly independent and span the left kernel of $\Gamma(a)$.
  \item The right kernel of $\Gamma(a)$ is the image of $\Psi(a)$, of dimension $u(w-1) + v\binom{w-1}{2}$.
  \item $\rank \Gamma(a) = v(w-1) + u$.
  \item $G_{u,v,w}$ is concise: $\Gamma$ is injective, no nonzero constant vector of $C_0$ is killed by $\Gamma(a)$ for all $a$, and no nonzero constant covector of $B_0^*$ is.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) If $\Gamma(a)(z, \beta) = 0$ then $\iota_s z = 0$. The Koszul complex of the nonzero vector $s$ on $\Lambda^\bullet S^*$ is exact, so $z = \iota_s \varepsilon$ for some $\varepsilon \in P^* \otimes \Lambda^2 S^*$. Since contractions with $x$ and with $s$ commute, $x \cdot z = \iota_s(x \cdot \varepsilon)$, and the first component gives $(\Id_Q \otimes \iota_s)(\beta + x \cdot \varepsilon) = 0$. By exactness again, $\beta = -x \cdot \varepsilon + (\Id_Q \otimes \iota_s)\gamma$ for some $\gamma$. Conversely $\Gamma(a) \Psi(a) = 0$, because $\iota_s^2 = 0$. The kernel of $\iota_s$ on $S^*$ and on $\Lambda^2 S^*$ has dimension $w-1$ and $\binom{w-1}{2}$, which gives the dimension count, and (c) follows.

(a) For $(z, \beta) \in C_0$ we have $\langle \ell_\nu(a), \Gamma(a)(z, \beta)\rangle = \langle \nu \otimes s, x \cdot z\rangle + \langle \nu \otimes s, (\Id_Q \otimes \iota_s)\beta\rangle - \langle x^{\mathsf T}(\nu), \iota_s z\rangle$. The middle term vanishes, being a $2$-form evaluated on $(s, s)$, and the first and last terms cancel. The $Q^* \otimes S$-components $\nu \otimes s$ are independent in $\nu$, and by (c) the left kernel has dimension $v$.

(d) $\Gamma(x, s) = 0$ forces $\iota_s z = 0$ for all $z$, so $s = 0$, and then $x \cdot z = 0$ for all $z$, so $x = 0$. If $\Gamma(a)(z, \beta) = 0$ for all $a$, then $\iota_s z = 0$ for all $s$, so $z = 0$, and then $\iota_s \beta = 0$ for all $s$, so $\beta = 0$. If $(\eta, \mu) \in (Q^* \otimes S) \oplus P$ satisfies $\langle (\eta, \mu), \Gamma(a)(\cdot)\rangle = 0$ for all $a$, then on the $z$-component $x^{\mathsf T}(\eta) + \mu \otimes s = 0$ in $P \otimes S$ for all $x$ and $s$, where $x^{\mathsf T}(\eta)$ contracts the $Q^*$-factor of $\eta$ with $x$. Taking $x = 0$ gives $\mu = 0$, and then $\eta = 0$.
\end{proof}

By Lemma~\ref{lem:G-kernels}, the rank drops only inside the linear subspace $\{s = 0\}$, of codimension $w \ge 2$. Only the inclusion is used below.

\begin{lemma}\label{lem:G-columns}
Let $v \ge 2$ and $w \ge 2$. Let $c \in B_0 \otimes A^*$ be a vector of linear forms with $\langle \ell_\nu(a), c(a)\rangle = 0$ for all $\nu$ and $a$. Then $c(a) = \Gamma(a)(z_0, \beta_0)$ for a unique constant $(z_0, \beta_0) \in C_0$. Moreover, no nonzero constant vector of $B_0$ is killed by all $\ell_\nu(a)$.
\end{lemma}

\begin{proof}
Write $c(x, s) = (\pi_1(x) + \kappa_1(s),\ \rho_1(x) + \sigma_1(s))$ with linear maps $\pi_1 \colon P \otimes Q \to Q \otimes S^*$, $\kappa_1 \colon S \to Q \otimes S^*$, $\rho_1 \colon P \otimes Q \to P^*$ and $\sigma_1 \colon S \to P^*$. The condition reads $\langle \nu \otimes s, \pi_1(x) + \kappa_1(s)\rangle = \langle x^{\mathsf T}(\nu), \rho_1(x) + \sigma_1(s)\rangle$, and we compare the parts of bidegree $(0,2)$, $(2,0)$ and $(1,1)$ in $(x, s)$. In bidegree $(0,2)$, $\langle \nu \otimes s, \kappa_1(s)\rangle = 0$ for all $\nu$ and $s$, so $\kappa_1$, viewed as a bilinear map $S \times S \to Q$, is alternating, that is $\kappa_1 = (\Id_Q \otimes \iota_s)\beta_0$ for a unique $\beta_0 \in Q \otimes \Lambda^2 S^*$. In bidegree $(2,0)$, $\langle x^{\mathsf T}(\nu), \rho_1(x)\rangle = 0$ for all $x, \nu$. Polarizing in $x$ and taking $x = p_1 \otimes q_1$, $x' = p_2 \otimes q_2$ with $q_1, q_2$ independent (possible as $v \ge 2$) and $\nu(q_1) = 1$, $\nu(q_2) = 0$, we get $\langle p_1, \rho_1(p_2 \otimes q_2)\rangle = 0$ for all $p_1$, so $\rho_1$ vanishes on all decomposable tensors, and $\rho_1 = 0$. In bidegree $(1,1)$, $\langle \nu \otimes s, \pi_1(x)\rangle = \langle x^{\mathsf T}(\nu), \sigma_1(s)\rangle$; with $z_0 \in P^* \otimes S^*$ the element corresponding to $\sigma_1$, the right side is $\langle \nu \otimes s, x \cdot z_0\rangle$, so $\pi_1(x) = x \cdot z_0$ and $\sigma_1(s) = \iota_s z_0$. Hence $c = \Gamma(\cdot)(z_0, \beta_0)$, and uniqueness follows from Lemma~\ref{lem:G-kernels}(d). For a constant $c = (c_1, c_2)$, the parts linear in $s$ and in $x$ give $c_1 = 0$ and $\langle x^{\mathsf T}(\nu), c_2\rangle = 0$ for all $x, \nu$, so $c_2 = 0$.
\end{proof}

\begin{lemma}\label{lem:G-rows}
Let $w \ge 3$. Let $\theta \in C_0^* \otimes A^*$ be a covector of linear forms with $\langle \theta(a), \Psi(a)(\varepsilon, \gamma)\rangle = 0$ for all $\varepsilon, \gamma$ and $a$. Then $\theta(a) = \langle (\eta, \mu), \Gamma(a)(\cdot)\rangle$ for a unique constant $(\eta, \mu) \in B_0^*$. Moreover, no nonzero constant covector of $C_0^*$ is killed by $\Psi(a)$ for all $a$.
\end{lemma}

\begin{proof}
Write $C_0^* = (P \otimes S) \oplus (Q^* \otimes \Lambda^2 S)$ and $\theta = (\theta_1, \theta_2)$, with $\theta_1 = \pi_1(x) + \kappa_1(s)$ and $\theta_2 = \pi_2(x) + \kappa_2(s)$. Under the pairing, the adjoint of $\iota_s$ is $s \wedge {}$. The condition splits into the $\gamma$-part, $s \wedge \theta_2(a) = 0$ in $Q^* \otimes \Lambda^3 S$, and the $\varepsilon$-part, $s \wedge \theta_1(a) = x^{\mathsf T}(\theta_2(a))$ in $P \otimes \Lambda^2 S$, where $x^{\mathsf T}$ contracts the $Q^*$-factor with $x$.

In the $\gamma$-part, bidegree $(1,1)$ gives $s \wedge \pi_2(x) = 0$ for all $s$. An element of $\Lambda^2 S$ whose wedge with every vector vanishes is zero when $w \ge 3$, so $\pi_2 = 0$. Bidegree $(0,2)$ gives $s \wedge \kappa_2(s) = 0$, where $\kappa_2 \in \Hom(S, Q^* \otimes \Lambda^2 S)$. As a $GL(S)$-module, $\Hom(S, \Lambda^2 S) \cong S \oplus N$, where $S$ embeds as $\eta' \mapsto (s \mapsto s \wedge \eta')$ and $N$, the kernel of the contraction to $S$, is irreducible. The map $\kappa_2 \mapsto (s \mapsto s \wedge \kappa_2(s))$ kills the summand $S$ and does not kill $N$: for a basis $e_1, \dots, e_w$ with dual basis $f_1, \dots, f_w$, the element $e_1 \wedge e_2 \otimes f_3 \in N$ gives $s \mapsto f_3(s)\, s \wedge e_1 \wedge e_2$, which is nonzero at $s = e_3$. Hence $\kappa_2(s) = s \wedge \eta$ for a unique $\eta \in Q^* \otimes S$.

In the $\varepsilon$-part, bidegree $(2,0)$ is now trivial. Bidegree $(0,2)$ gives $s \wedge \kappa_1(s) = 0$ in $P \otimes \Lambda^2 S$. Since $\Hom(S, S) = \C \Id \oplus \mathfrak{sl}(S)$, and $e_1 \otimes f_2 \in \mathfrak{sl}(S)$ gives $s \mapsto f_2(s)\, s \wedge e_1 \neq 0$, we get $\kappa_1(s) = \mu \otimes s$ for a unique $\mu \in P$. Bidegree $(1,1)$ gives $s \wedge \pi_1(x) = x^{\mathsf T}(s \wedge \eta) = s \wedge x^{\mathsf T}(\eta)$, so $s \wedge (\pi_1(x) - x^{\mathsf T}(\eta)) = 0$ for all $s$. Since $w \ge 2$, this forces $\pi_1(x) = x^{\mathsf T}(\eta)$.

Thus $\theta = (x^{\mathsf T}(\eta) + \mu \otimes s,\ s \wedge \eta)$. This is exactly the covector $\langle (\eta, \mu), \Gamma(a)(\cdot)\rangle$: its $z$-component is $x^{\mathsf T}(\eta) + \mu \otimes s$, and its $\beta$-component is $s \wedge \eta$. Uniqueness follows from Lemma~\ref{lem:G-kernels}(d). For a constant covector $(\theta_1, \theta_2)$, the same comparison gives $s \wedge \theta_2 = 0$ for all $s$, so $\theta_2 = 0$; then $s \wedge \theta_1 = 0$ for all $s$, so $\theta_1 = 0$.
\end{proof}

\begin{proposition}\label{prop:G-unexp}
For $v \ge 2$ and $w \ge 3$, $G_{u,v,w}$ is unexpandable.
\end{proposition}

\begin{proof}
The proof of Lemma~\ref{lem:expansion} applies verbatim, with $L$ replaced by the covectors $\ell_\nu$, with $K$ replaced by $\Psi$, and with the dense set $\{a_1 \neq 0\}$ replaced by $\{s \neq 0\}$. The inputs are Lemma~\ref{lem:G-kernels}(a)--(c) for the kernels at points of maximal rank, Lemma~\ref{lem:G-columns} for the columns and Lemma~\ref{lem:G-rows} for the rows, including the statements about constant vectors.
\end{proof}

\begin{proposition}\label{prop:G-unlift}
For $v \ge 2$ and $w \ge 2$, $\RND(G_{u,v,w}) = G_{u,v,w}$.
\end{proposition}

\begin{proof}
Let $Y \in \Hom(C_0, B_0)$ lie in $\RND(G_{u,v,w})$. By Lemma~\ref{lem:G-kernels}, $\langle \ell_\nu(a), Y \Psi(a)(\varepsilon, \gamma)\rangle = 0$ for all $a$ with $s \neq 0$, hence identically. For fixed $(\varepsilon, \gamma)$, the vector $Y\Psi(a)(\varepsilon, \gamma)$ is linear in $a$, so by Lemma~\ref{lem:G-columns} it equals $\Gamma(a) \Theta(\varepsilon, \gamma)$ for a unique constant $\Theta(\varepsilon, \gamma) \in C_0$. By uniqueness $\Theta$ is linear, and
\[
Y \Psi(a) = \Gamma(a) \Theta \qquad \text{for all } a.
\]
Write $Y = \bigl(\begin{smallmatrix} Y_{11} & Y_{12} \\ Y_{21} & Y_{22} \end{smallmatrix}\bigr)$ with respect to $C_0 = (P^* \otimes S^*) \oplus (Q \otimes \Lambda^2 S^*)$ and $B_0 = (Q \otimes S^*) \oplus P^*$, and write $\Theta = (\Theta_1, \Theta_2)$. Comparing the parts linear in $x$ and in $s$ of both components gives the following.
\begin{enumerate}[label=(\roman*)]
  \item $P^*$-component, $x$-part: $Y_{22}(x \cdot \varepsilon) = 0$. The elements $x \cdot \varepsilon$ span $Q \otimes \Lambda^2 S^*$, so $Y_{22} = 0$.
  \item $P^*$-component, $s$-part, using (i): $Y_{21}(\iota_s \varepsilon) = \iota_s \Theta_1(\varepsilon, \gamma)$. With $\varepsilon = 0$ this gives $\iota_s \Theta_1(0, \gamma) = 0$ for all $s$, so $\Theta_1(0, \cdot) = 0$.
  \item $Q \otimes S^*$-component, $x$-part: $-Y_{12}(x \cdot \varepsilon) = x \cdot \Theta_1(\varepsilon)$.
  \item $Q \otimes S^*$-component, $s$-part: $Y_{11}(\iota_s \varepsilon) + Y_{12}(\iota_s \gamma) = \iota_s \Theta_2(\varepsilon, \gamma)$.
\end{enumerate}
In (iii) take $x = p \otimes q$ and $\varepsilon = \mu \otimes \alpha$ with $\mu \in P^*$, $\alpha \in \Lambda^2 S^*$. Then $x \cdot \varepsilon = \mu(p)\, q \otimes \alpha$, and $x \cdot \Theta_1(\varepsilon) = q \otimes \langle p, \Theta_1(\mu \otimes \alpha)\rangle$, where the bracket contracts the $P^*$-factor. Choosing $\mu(p) = 1$, we see that $Y_{12}(q \otimes \alpha) \in q \otimes S^*$ for every $q$ and $\alpha$. Since $v \ge 2$, a linear map sending every $q \otimes \alpha$ into $q \otimes S^*$ has the form $\Id_Q \otimes y$ for a linear map $y \colon \Lambda^2 S^* \to S^*$. Then (iii) gives $\langle p, \Theta_1(\mu \otimes \alpha)\rangle = -\mu(p)\, y(\alpha)$ for all $p$, that is $\Theta_1 = -\Id_{P^*} \otimes y$. Substituting in (ii) with $\varepsilon = \mu \otimes \alpha$ gives $Y_{21}(\mu \otimes \iota_s \alpha) = -\mu\, \langle s, y(\alpha)\rangle$. The elements $\iota_s \alpha$ span $S^*$, so $Y_{21} = \Id_{P^*} \otimes s_0$ for a unique $s_0 \in S = (S^*)^*$, that is $Y_{21}(z) = \iota_{s_0} z$. Moreover $\alpha(s, s_0) = -\langle s, y(\alpha)\rangle$ for all $s$, so $y(\alpha) = \alpha(s_0, \cdot) = \iota_{s_0} \alpha$.

In (iv) with $\varepsilon = 0$: $\iota_{s_0} \iota_s \gamma = \iota_s \Theta_2(0, \gamma)$, and $\iota_{s_0} \iota_s = -\iota_s \iota_{s_0}$. So $\iota_s\bigl(\Theta_2(0, \gamma) + \iota_{s_0} \gamma\bigr) = 0$ for all $s$, which forces $\Theta_2(0, \gamma) = -\iota_{s_0} \gamma$. In (iv) with $\gamma = 0$ and $\varepsilon = \mu \otimes \alpha$: $Y_{11}(\mu \otimes \iota_s \alpha) = \iota_s \Theta_2(\mu \otimes \alpha, 0)$. For fixed $\mu$, define $Y_\mu \colon S^* \to Q \otimes S^*$ and $\Theta_\mu \colon \Lambda^2 S^* \to Q \otimes \Lambda^2 S^*$ by $Y_\mu(\zeta) = Y_{11}(\mu \otimes \zeta)$ and $\Theta_\mu(\alpha) = \Theta_2(\mu \otimes \alpha, 0)$. Then
\[
Y_\mu(\iota_s \alpha) = \iota_s \Theta_\mu(\alpha) \qquad \text{for all } s \in S,\ \alpha \in \Lambda^2 S^*.
\]
We claim that $Y_\mu = q_\mu \otimes \Id_{S^*}$ and $\Theta_\mu = q_\mu \otimes \Id_{\Lambda^2 S^*}$ for some $q_\mu \in Q$. Taking components along a basis of $Q$, it suffices to treat the scalar equation $Y'(\iota_s \alpha) = \iota_s \Theta'(\alpha)$ with $Y' \in \End(S^*)$ and $\Theta' \in \End(\Lambda^2 S^*)$. Let $\alpha = f_1 \wedge f_2$ be decomposable. Every $s$ in $\ker f_1 \cap \ker f_2$ has $\iota_s \alpha = 0$, so $\iota_s \Theta'(\alpha) = 0$ for all such $s$, and therefore $\Theta'(\alpha) \in \Lambda^2 \langle f_1, f_2\rangle = \C \alpha$. A linear map of $\Lambda^2 S^*$ for which every decomposable vector is an eigenvector is a scalar $t$: the decomposable vectors span, and if two of them, $\alpha$ and $\alpha'$, had different eigenvalues, choose a chain $\alpha = f_1 \wedge f_2$, $f_1 \wedge f_3$, $\dots$ whose consecutive terms have decomposable sums; such a sum is an eigenvector, so consecutive eigenvalues agree. Then $Y'(\iota_s \alpha) = t\, \iota_s \alpha$, and the elements $\iota_s \alpha$ span $S^*$, so $Y' = t \Id$. The vector $q_\mu$ depends linearly on $\mu$, so $q_\mu = x_0(\mu)$ for a unique $x_0 \in P \otimes Q$. Then $Y_{11} = x_0 \cdot {}$ and $\Theta_2(\cdot, 0) = x_0 \cdot {}$.

Altogether $Y = \Gamma(x_0, s_0)$, and $\Theta = -\Psi(x_0, s_0)$ as a check. So $\RND \subseteq G_{u,v,w}$, and the reverse inclusion always holds.
\end{proof}

\begin{proposition}\label{prop:G-indec}
For $w \ge 3$, the image sheaves of $G_{u,v,w}$ and of its transpose are simple. In particular $G_{u,v,w}$ is strongly indecomposable.
\end{proposition}

\begin{proof}
Let $\Lambda \colon Q^* \otimes R(-1) \to B_0^* \otimes R$ send $\nu$ to $\ell_\nu$, and let $M = \coker \Lambda$. The left kernel of $\Gamma$, as a submodule of $B_0^* \otimes R$, is reflexive of rank $v$, and it contains the image of $\Lambda$, which is free. By Lemma~\ref{lem:G-kernels}(a) they agree away from $\{s = 0\}$, which has codimension $w \ge 2$, so they are equal. Hence the module generated by the rows of $\Gamma$ is isomorphic to $M$. The $v \times v$ minors of $\Lambda$ include $s_l^v$ for each coordinate $s_l$ of $S$, coming from the block $\nu \mapsto \nu \otimes s_l$, so their zero set lies in $\{s = 0\}$, of codimension $w \ge 3$. Therefore $M$, which has projective dimension one, is reflexive, and as in Proposition~\ref{prop:indec} the endomorphisms of the row image sheaf are $\End_R(M)_0$.

A degree-zero endomorphism of $M$ lifts uniquely to a constant $\Phi \in \End(B_0^*)$ with $\Phi \ell_\nu = \ell_{\tau\nu}$ for a constant $\tau \in \End(Q^*)$. Uniqueness holds because $\im \Lambda$ has no elements of degree zero. In blocks with respect to $B_0^* = (Q^* \otimes S) \oplus P$:
\begin{itemize}
  \item the part linear in $x$ of the first component gives $\Phi_{12}(x^{\mathsf T}\nu) = 0$, so $\Phi_{12} = 0$;
  \item the part linear in $s$ of the first component gives $\Phi_{11}(\nu \otimes s) = \tau\nu \otimes s$, so $\Phi_{11} = \tau \otimes \Id_S$;
  \item the part linear in $s$ of the second component gives $\Phi_{21} = 0$;
  \item the part linear in $x$ of the second component gives $\Phi_{22}(x^{\mathsf T}\nu) = x^{\mathsf T}(\tau\nu)$. With $x = p \otimes q$ this reads $\nu(q)\, \Phi_{22}(p) = (\tau\nu)(q)\, p$, so $\Phi_{22} = c \Id_P$ and $\tau = c \Id$.
\end{itemize}
Hence $\End_R(M)_0 = \C$.

For the columns, the rank of $\Gamma$ drops only on $\{s = 0\}$, so the column image sheaf agrees with $\widetilde{\ker \Lambda^{\mathsf T}} = \widetilde{M^*}$ outside codimension two, and its reflexive hull is $\widetilde{M^*}$. Since $M$ is reflexive, $\End_R(M^*)$ is anti-isomorphic to $\End_R(M)$, and the argument of Proposition~\ref{prop:indec} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
By Lemma~\ref{lem:G-kernels} the bounded rank is $v(w-1) + u$, attained at every point with $s \neq 0$. Propositions~\ref{prop:G-unexp}, \ref{prop:G-unlift} and~\ref{prop:G-indec} show that $G_{u,v,w}$ is basic, and hence primitive.

The left corank is $v \ge 2$, and the right corank is $u(w-1) + v\binom{w-1}{2} \ge 2$. The space $\Lambda^2 \C^{2q+1}$ has corank one on both sides. The space $\C^a \subseteq \Hom(\C^a, \Lambda^2 \C^a)$ has corank one on one side, and so does its transpose. Nor is it contained in a compression space of the same bounded rank $r = r_1 + r_2$, in which every matrix maps a fixed subspace $C' \subseteq C_0$ of codimension $r_2$ into a fixed subspace $B' \subseteq B_0$ of dimension $r_1$: at a point $a$ of rank $r$ this forces $\ker \Gamma(a) \subseteq C'$ and $\im \Gamma(a) \supseteq B'$, while the right kernels $\im \Psi(a)$ span $C_0$ (they contain $(\iota_s \varepsilon, -x \cdot \varepsilon)$ and $(0, \iota_s \gamma)$, and $w \ge 3$) and the left kernels span $B_0^*$ (they contain $(\nu \otimes s, -x^{\mathsf T}\nu)$); so $C' = C_0$, $r_2 = 0$, and then every image lies in $B'$ of dimension $r$, which contradicts the spanning of the left kernels. Since coranks and conciseness are isomorphism invariants, $G_{u,v,w}$ is not isomorphic to a classical space or to the transpose of one.
\end{proof}

\begin{remark}\label{rem:G-small}
For $u = v = 1$ the space is classical: $G_{1,1,w}$ is $\C^{w+1} \subseteq \Hom(\Lambda^2 \C^{w+1}, \C^{w+1})$. For $v = 1$ and $u \ge 2$, $G_{u,1,w}$ is $\C^{w+u} \subseteq \Hom(\Lambda^2 \C^{w+u}, \C^{w+u})$ with the $\binom{u}{2}$ columns indexed by $\Lambda^2$ of the first $u$ coordinates removed, so it is expandable and not basic. For $w = 2$, Lemma~\ref{lem:G-rows} fails only for $u = 1$, where $\binom{v}{2}$ further linear rows appear. The space $G_{k,k,2}$ is the $(k^2+2)$-dimensional space of $3k \times 3k$ matrices of bounded rank $2k$ in~\cite[Section~7]{HL23}. By Corollary~\ref{cor:HL35} with $k = 1$, $G_{2,2,2}$ is isomorphic to Case~(III). The proof of Proposition~\ref{prop:G-indec} needs $w \ge 3$, and the cases with $w = 2$ remain open.
\end{remark}

\begin{corollary}\label{cor:HL35}
Let $k \ge 1$ and let $T_k$ be the space of bounded rank $4k^2$ of~\cite[Section~3.5]{HL23}, with $\dim U = \dim V = \dim W = 2k$. Then $T_k$ is isomorphic to the restriction of $G_{2k,2k,2k}$ to the columns $(P^* \otimes S^*) \oplus (Q \otimes \C\omega)$ for a nondegenerate $\omega \in \Lambda^2 S^*$, and the maximal column expansion of $T_k$ is $G_{2k,2k,2k}$. In particular $T_k$ is not basic for $k \ge 2$.
\end{corollary}

\begin{proof}
Identify $U$, $V$ and $W$ with $P$, $Q$ and $S$, and use the symplectic forms $\omega_U$, $\omega_V$ and $\omega_W$ to identify $P$, $Q$ and $S$ with their duals. In this way the three summands of the tensor of~\cite[Section~3.5]{HL23} become the three blocks of $\Gamma$ restricted to the stated columns, up to one sign per block. These signs are absorbed by changing the signs of $x$, of $s$, of the $P^*$-rows and of the $Q \otimes \C\omega$-columns.

The restriction $\Gamma'$ has the same image as $\Gamma$ at every point with $s \neq 0$ and $x \colon P^* \to Q$ invertible. Indeed, already the columns $P^* \otimes S^*$ give the whole image: $\iota_s z$ ranges over $P^*$, and on $\{\iota_s z = 0\} = P^* \otimes s^\perp$, where $s^\perp \subseteq S^*$ is the annihilator of $s$, the vector $x \cdot z$ ranges over $x(P^*) \otimes s^\perp = Q \otimes s^\perp$; this has dimension $u + v(w-1)$. Hence $\Gamma'$ has bounded rank $v(w-1) + u$ and left kernel spanned by the $\ell_\nu$. By Lemma~\ref{lem:G-columns}, the linear columns killed by the $\ell_\nu$ are exactly the columns of $G_{2k,2k,2k}$, of which there are $4k^3 + 2k^2$. The restriction has $4k^2 + 2k$ columns, which is fewer for $k \ge 2$.
\end{proof}

\begin{remark}\label{rem:manivel}
In the same way, the three-block construction attributed to Manivel in~\cite[Section~7]{HL23} is a restriction of $G_{k,k,3}$ to $(P^* \otimes S^*) \oplus (Q \otimes \C\beta)$ for one $\beta \in \Lambda^2 S^*$; the condition $\sum a_i b_i = 0$ there is $\langle s, \iota_s \beta\rangle = 0$. For $k \ge 2$, Lemma~\ref{lem:G-columns} applies, so it is column-expandable with maximal column expansion $G_{k,k,3}$, and it is not basic.
\end{remark}

\section*{Computations}
The ancillary Macaulay2~\cite{M2} script \texttt{scripts/verify\_Ep.m2} verifies the following, for $3 \le p \le 6$ and in exact arithmetic over $\mathbb{Q}$: that $E_p$ has generic rank $p + 1$; that the solutions of $L Y K = 0$ form a space of dimension $2p$; the kernels of Lemma~\ref{lem:kernels}; parts (a) and (b) of Proposition~\ref{prop:unexp}; the degree-two generators of Remark~\ref{rem:not-exact}; and that $H^0(\End)$ of both image sheaves is one-dimensional. Its recorded output is \texttt{runs/verify\_Ep.out}. The script \texttt{scripts/verify\_G.m2} checks, in exact arithmetic over $\mathbb{Q}$ for nine triples $(u,v,w)$ with $v \ge 2$ and $w \ge 3$, the generic rank of $G_{u,v,w}$, the degrees of its kernel generators, Lemmas~\ref{lem:G-columns} and~\ref{lem:G-rows} as counts of degree-one generators, conciseness, an upper bound for $\dim \RND$ at twelve random points, and, in six cases, that $H^0(\End)$ of both image sheaves is one-dimensional; its output is \texttt{runs/verify\_G.out}.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}